\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1in,vmargin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{174A5D}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Zhongpai Gao},
pdftitle={Prime elements in moving windows over real quadratic fields}]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\OO}{\mathcal O}
\newcommand{\m}{\mathfrak m}
\newcommand{\p}{\mathfrak p}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fb}{\mathfrak b}
\newcommand{\fc}{\mathfrak c}
\newcommand{\fd}{\mathfrak d}
\newcommand{\fe}{\mathfrak e}
\newcommand{\fg}{\mathfrak g}
\newcommand{\fh}{\mathfrak h}
\newcommand{\fm}{\mathfrak u}
\newcommand{\fnn}{\mathfrak v}
\newcommand{\N}{\mathrm N}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\one}{\mathbf 1}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\av}{\mathbb E}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\cond}{\mathcal C}
\newcommand{\J}{\mathcal J}

\title{\vspace{-2em}\color{ink}\Large\bfseries
Prime elements in moving windows\\[2pt] over real quadratic fields}
\author{Zhongpai Gao}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A prime element of a real quadratic field has two real images.
We measure their size by the absolute value of their product
and their imbalance by the logarithm of the ratio of their
absolute values. How precisely can we specify both quantities
and still count primes in a single residue class?

Let $X$ be the norm scale and $Q$ the norm of any odd modulus.
Write $\Delta$ for the relative width of the norm interval
and $\ell$ for the width of the second interval, in units
where multiplication by a fundamental unit shifts it by one.
For each invertible residue class we obtain a relative error
that decreases as a power of $X$ whenever
$Q/(\Delta\ell)\le X^{0.32624}$.

For a fixed modulus, one width can be $X^{-0.32624}$ when
the other is one. If the two widths are equal, a second
estimate allows both to be $X^{-1/6+\eta}$ for any fixed
$0<\eta<1/6$. The first estimate uses the fact that two
nearby generators in the same class differ by an element of
the modulus ideal. The proof uses Liu's bound on the zeros
of unitary Hecke $L$-functions and OpenAI's theorem for
finite-order characters.
\end{abstract}

\section{Counting prime elements}

Consider $3+\sqrt2$. The product of its two real images is
$(3+\sqrt2)(3-\sqrt2)=7$, so it generates a prime ideal.
Multiplying by $1+\sqrt2$ leaves the absolute norm equal to seven
but multiplies the ratio of the two absolute values by
$(1+\sqrt2)^2$. A congruence restricts which powers of this unit
we may use. After dividing the logarithm of the ratio by
$2\log(1+\sqrt2)$, each multiplication adds exactly one.

The same coordinates work in every real quadratic field. With a
fixed modulus, for instance, we can take the full norm interval
$(X,2X]$ and an interval of width $X^{-0.32}$ in the second
coordinate. Requiring both widths to shrink this fast would put
the problem outside our range.

Let $K$ be a fixed real quadratic field, with embeddings
$\sigma_1,\sigma_2$, class number $h_K$ and ring of integers $\OO$.
Choose a fundamental unit $\epsilon_0$ with $\sigma_1\epsilon_0>1$.
Put $L=\log\sigma_1\epsilon_0$ and
\[
 x(\alpha)=\frac{\log|\sigma_1\alpha/\sigma_2\alpha|}{2L},
 \qquad \N\alpha=|\sigma_1\alpha\,\sigma_2\alpha|.
\]
Thus $x(\epsilon_0)=1$. We impose no sign conditions at infinity.
An element is prime if it generates a nonzero prime ideal.

Let $\m$ be a nontrivial integral ideal prime to $2$ and put
\[
 Q=\N\m,\qquad \phi(\m)=|(\OO/\m)^\times|,\qquad
 P=\max_{\p\mid\m}\N\p.
\]
For $X\ge2$, $0<\Delta,\ell\le1$, any half-open interval $I$
of length $\ell$ on the real line, and $a\in(\OO/\m)^\times$, let
\[
 \Theta(a,I)=
 \sum_{\substack{\alpha\ {\rm prime},\ \alpha\equiv a\bmod\m\\
        X<\N\alpha\le X(1+\Delta),\ x(\alpha)\in I}}\log\N\alpha .
\]
The position of $I$ is unrestricted. A prime ideal can contribute
at most once, since the sign is fixed by the residue and the interval
has length at most one.

\paragraph{Zero estimates.}
Here (H) denotes the bound \(B\) in Theorem~\ref{thm:prime}
on the real parts of nontrivial zeros of unitary Hecke functions,
and (F) the critical-line assertion for finite-order characters.
The numerical window estimates below use both inputs. In the
angular decomposition, (F) removes the frequency zero from the
large-zero count. The endpoint (H) bounds the nonzero frequencies.
We give the sources and their roles after the examples.

\begin{theorem}\label{thm:prime}
Write $w=\min(\ell,\Delta)$ and put
\[
 E=\frac Q{\Delta\ell},\qquad D=\frac Q{w^2},\qquad
 A=\sqrt{DE}=\frac Q{w\sqrt{\Delta\ell}},\qquad B=0.8475127441296088.
\]
For $A\le X^{1/3}$ and every $\eps>0$,
\begin{equation}\label{eq:main}
 \Theta(a,I)=\frac{2X\Delta\ell}{h_K\phi(\m)}
 \left[1+O_{K,\eps}\left(
 P X^\eps\left\{\sqrt{A/X^{1/3}}+
             (D^2/X)^{1-B}\right\}\right)\right].
\end{equation}
If the signs of both real embeddings are prescribed, divide the
main term by four, with the same relative error.
In particular, if the prime divisors of $\m$ lie in a fixed finite
set and $A\le X^{1/3-\delta}$ with $0<\delta<1/3$, the relative
error is $O(X^{-c})$ for some $c>0$ depending on $\delta$.
\end{theorem}

\begin{theorem}[An area bound for any odd modulus]\label{thm:area}
With $E,B$ as above put
\[
     \omega_*=(3-2B)/4=0.3262436279351956,\qquad
     r_*=(1-B)/\omega_* .
\]
For $E\le X^{\omega_*}$ the same main term and sign convention give
\[
 \Theta(a,I)=\frac{2X\Delta\ell}{h_K\phi(\m)}
     \left(1+O_{K,\eps}\left(X^\eps(E/X^{\omega_*})^{r_*}\right)\right).
\]
There is no dependence on the largest prime factor of the modulus
in this error term.
\end{theorem}

For example, $Q\le X^{0.1}$ and $\Delta=\ell=X^{-0.11}$ give
$E\le X^{0.32}$. The modulus may itself be prime. For $Q$ fixed,
$\Delta=1$ and $\ell=X^{-0.32}$ the same estimate applies.
Theorem~\ref{thm:prime} retains an advantage for comparable widths
and moduli supported on small primes.

\paragraph{When the widths differ.}
The quantity $E$ measures the reciprocal volume per residue class.
The largest real frequency needed to see the narrower interval
leads to $D$. If we use only $D$, the cost is the same as if both
intervals were narrow. Keeping $E$ as well replaces $D$ in the
first error by the geometric mean $A$. Indeed $E\le A\le D$ and
$D\le E^2$, hence $D\le A^{4/3}$. In particular the second error
saves a power throughout $A\le X^{1/3}$ when $P$ is bounded.

For a fixed modulus, write $\Delta=X^{-u}$ and $\ell=X^{-v}$.
Theorem~\ref{thm:prime} gives a power saving whenever
\[
  3\max(u,v)+\min(u,v)<2/3 .
\]
Equal exponents may be any fixed value below $1/6$. If one is
zero, Theorem~\ref{thm:prime} permits the other to approach $2/9$.
Theorem~\ref{thm:area} improves that endpoint to $\omega_*$.
More precisely, for $u\ge v$ the upper limits on $u$ are
$(2/3-v)/3$ and $\omega_*-v$. The second is larger exactly when
$v<(3\omega_*-2/3)/2$, about $0.1560$. The estimates apply to
each residue class separately, with no averaging over endpoints.

For example, take $\m=7^j\OO$ over $\Q(\sqrt2)$ with
$7^j\asymp X^{1/10}$, $\Delta=1$ and $\ell=X^{-1/12}$.
Then $D\asymp X^{11/30}$ exceeds $X^{1/3}$, but
$A\asymp X^{13/40}$ gives a relative error
$O_\eps(X^{-1/240+\eps})$. A large prime divisor of the modulus
can make the factor $P$ in \eqref{eq:main} prohibitive.

\paragraph{Inputs and comparison.}
We use the assertion of \cite[Theorem 1.1]{Liu} that every
nontrivial zero of a unitary Hecke $L$-function has real part
at most $B$. This is (H), used with the hypotheses of that preprint.
The density argument below also uses the finite-order Hecke theorem
of \cite[Corollary 1.2]{ERH} for (F). Neither input is reproved here.

Mitsui's prime element theorem and Kai's refinement \cite{Kai}
address residue classes in archimedean regions. Coleman \cite{Coleman}
studied prime values of norm forms. Baier and Roy \cite{BR}
treat ideal classes and short sectors in real quadratic fields.
Khale, O'Kuhn, Panidapu, Sun and Zhang \cite{KOPSZ} count rational
primes represented by norms and prove an average theorem over
progressions. The closest comparison is Baier and Molla
\cite[Theorem 1]{BM}. They impose a congruence on the generator
in a real quadratic sector and sum the maximal error over moduli.
Their constants may depend on the sector. Here the modulus is
individual and the width may shrink with $X$. We use a stronger zero-free input. Theorem~\ref{thm:area}
allows arbitrary odd moduli.
Wang and Zhao \cite[\S6]{WZ} use estimates over
residue characters in a problem on sums of squares of prime elements.
For a related use of a zero-free strip in imaginary quadratic
prime element sums see \cite[\S11]{CM}.
Our question concerns an individual generator class modulo a
growing ideal, with a power error and separate control of the two
widths. We make no claim of the shortest sector for fixed modulus.

\paragraph{Why the modulus matters.}
A direct use of the zero-free bound gives an absolute error about
$X^B$, regardless of the modulus. The main term can be much smaller.
Instead we count the few characters for which a zero comes close
to $B$. We compare two characters by dividing one by the other.
Their quotient has a small conductor if the finite parts agree
sufficiently far down the modulus and the two real frequencies
and zero heights are close. This gives the first density bound in
Section~\ref{sec:density}. For the second we count pairs of nearby
generators whose difference lies in the modulus ideal. Section~\ref{sec:cut} proves
both main estimates. Section~\ref{sec:seven} allows a different
window for every target ray class, with a fixed starting class.
Section~\ref{sec:signed} treats signed ideal pairs.

\section{A congruence and an interval form one condition}\label{sec:char}

Write $e(t)=\exp(2\pi\ii t)$. Use the ordinary ray class group
$H$ modulo $\m$ with no infinite places. Let
\[
 G=(\OO/\m)^\times/\{\pm1\},\qquad
 d=\ord_G(\epsilon_0).
\]
The ray class exact sequence gives
\begin{equation}\label{eq:mass}
 d|H|=h_K\phi(\m)/2.
\end{equation}
Indeed the kernel of the map to the ordinary class group is
$G/\langle\epsilon_0\rangle$. For each integer $f$ choose a
unitary Hecke character $\chi_f$ on ideals prime to $\m$ satisfying
\[
 \chi_f((\alpha))=e(fx(\alpha)/d)\quad(\alpha\equiv1\bmod\m).
\]
This is well-defined because a unit congruent to one has its
exponent divisible by $d$. Extend the character to the ideal group
by taking roots along the cyclic factors of its finite quotient
$H$. All the extensions are $\chi_f\psi$ with $\psi\in\widehat H$.
Take $\chi_0=1$. Their finite conductors divide $\m$, and their
two real parameters are $\pm\pi f/(Ld)$ up to the convention
for archimedean local factors. Only $f=0,\psi=1$ gives a norm power.

Lift $a$ to $b\in\OO$ prime to $\m$. An ideal $\fa$ has a generator
$\alpha\equiv a$ exactly when its class in $H$ is $[(b)]$.
Then the possible $x(\alpha)$ form one residue modulo $d$,
since $\epsilon_0^d$ can be given a unique sign making it
one modulo $\m$. For a smooth compactly supported $V$ on $\R$ put
$\widehat V(y)=\int V(t)e(-yt)\dd t$. Fourier expansion on the
circle of length $d$ and character orthogonality give
\begin{equation}\label{eq:expansion}
 \sum_{\substack{(\alpha)=\fa\\\alpha\equiv a\bmod\m}}V(x(\alpha))
 =
 \frac{1}{d|H|}\sum_{f\in\Z}\widehat V(f/d)
 e(fx(b)/d)\sum_{\psi\in\widehat H}
   (\chi_f\psi)(\fa/(b)).
\end{equation}
The factor outside the two sums explains the constant in
\eqref{eq:main}. In particular the finite character on residue
units need not itself be trivial on global units.

\paragraph{Prescribed signs.}
Use instead the ray group including both real places. Let $d$
now be the index in $\Z$ of the exponents $k$ for which
$\epsilon_0^k$ is totally positive and congruent to one.
The image of the units in the product of the residue group
and the two sign groups has size $2d$, since its kernel is
generated by $\epsilon_0^d$. Thus $d|H|=2h_K\phi(\m)$.
Take $b$ in the required residue class with the two specified
signs, possible by weak approximation. In constructing $\chi_f$
impose its defining rule on totally positive $\alpha\equiv1$.
Then \eqref{eq:expansion} counts precisely the prescribed signs.
Finite conductors are unchanged as bounds, and either parity
in a real gamma factor is allowed in the estimates below.
This proves the factor of four in Theorem~\ref{thm:prime}.

\section{Counting zeros with varying real parameters}\label{sec:density}

A zero of one character can contribute a large error. The aim is
to show that few characters have such zeros, even when both the
residue class and the angular frequency are involved. We first
associate a large sum to each zero. We then bound how often sums
with the same coefficients can all be large.

For $2/3\le\sigma\le B$ define
\[
 r(\sigma)=\max\left\{2(1-\sigma),
                     \frac{3(1-\sigma)}{3\sigma-1}\right\}.
\]
It is decreasing and convex, and
\[
 r(2/3)=1,\qquad r(7/9)=1/2,\qquad r(B)=2(1-B).
\]
Use primitive $L$-functions for the zeros, counted with multiplicity.

\begin{proposition}\label{prop:density}
Let $U,T\ge1$, $R=\max(U,T)$ and $C=c_K QR^2$ with $c_K$
sufficiently large. Then
\begin{equation}\label{eq:density}
 \sum_{|f|\le dU}\ \sum_{\psi\in\widehat H}
 \#\{\rho=\beta+\ii\gamma:L(\rho,\chi_f\psi)=0,\
                     \beta\ge\sigma,\ |\gamma|\le T\}
 \ll_{K,\sigma,\eps} P C^{r(\sigma)+\eps}.
\end{equation}
\end{proposition}

The conductor here is the finite conductor norm times the product
of $1+|t-t_i|$ over the two real parameters $t_i$, up to fixed
field constants. We use the classical Hecke functional equation,
Stirling's formula and the Euler product in the standard form
of \cite[Chapter 5]{IK}. In particular on $\re s=-a$, $a>0$ fixed,
the primitive function is $O_{K,a}(\cond(t)^{1/2+a})$.
On bounded strips it has polynomial growth away from poles.
A unit interval about $t$ contains $O_K(\log(2\cond(t)))$
nontrivial zeros, by Jensen's formula on concentric disks about
$2+\ii t$, using the Euler lower bound there and removing a
possible pole. The conductor is comparable at heights a bounded
distance apart.

\subsection{Detecting one zero}

We give details because the upper bound $C$ can greatly exceed
the conductor of some members. The argument follows the detection
step of \cite[Lemma 4.3]{Liu}. In the large-value argument that
follows, the real parameters will also vary.

\begin{lemma}\label{lem:detect}
Fix $0<\kappa<1/100$ and put $\lambda=\kappa/100$.
For a primitive non-norm character $\chi$ and a zero
$\beta+\ii\gamma$ with $\beta\ge\sigma$ and $\cond(\gamma)\le C$,
there is, for sufficiently large $C$, a dyadic length
$C^\lambda\le D_0\le C^{1/2+\lambda}$ such that
\begin{equation}\label{eq:large}
 \left|\sum_{\fa} c(\fa)\chi(\fa)(\N\fa)^{-\ii\gamma}\right|
       \gg_\kappa D_0^{\sigma-\kappa}.
\end{equation}
The coefficients are bounded, supported on $\N\fa\asymp D_0$ and
can be chosen from $O_\kappa(C^{2\kappa})$ common lists, including
all lengths. Here and below $K$ is fixed.
\end{lemma}
\begin{proof}
Let $V$ be smooth on the positive axis, equal to one through
one and zero from two onwards. Write $a=\N\fa$, $\rho=\beta+\ii\gamma$,
$Z=C^{1/2}$ and $M=C^{1/10}$. Consider
\[
 I=\sum_{\fa}\mu_K(\fa)\chi(\fa)a^{-\rho}V(a/M),\qquad
 S=\sum_{\fa}\chi(\fa)a^{-\rho}V(a/Z).
\]
We first allow a smooth weight in $a/D_0$ in \eqref{eq:large},
with coefficients $1$ or $\mu_K$, and with all derivatives
bounded independently of the character and the zero. We explain
the reduction to common lists at the end. Suppose all such sums
needed below are smaller than $D_0^{\sigma-\kappa}$.

Partition each variable smoothly into dyadic blocks. Blocks shorter
than $C^\lambda$ together cost $O(C^\lambda)$ with the factor
$a^{-\beta}$ retained. Each longer block in $I,S$ costs
$O(D_0^{-\kappa})$ after incorporating $(a/D_0)^{-\beta}$
in the test. In particular $I\ll C^\lambda\log C$.
In $IS$ the portion weighted by $V(2ab/M)$, $b=\N\fb$, equals
one by M\"obius inversion. On its support both original cutoffs
are one. The remainder has $ab>M/2$. In a transition block with
$ab\asymp M$ separate the weight $1-V(2ab/M)$ by its Fourier
series in $\log(a/D_1)+\log(b/D_2)$, where $D_1,D_2$ are the two
lengths. Use a smooth periodic extension on a fixed larger interval.
Its coefficients decay faster than any power uniformly. A frequency
$j$ may cost $(1+|j|)^2$ in each bound, absorbed by this decay.
If one block is short, the other has length $\gg C^{1/10-\lambda}$
and $C^\lambda C^{-\kappa(1/10-\lambda)}=o(1)$ with room for
logarithms. If both are long, their two savings suffice.
Thus $IS=1+o(1)$.

Alternatively, Mellin inversion for $S$ gives an integral of
$\widetilde V(s-\rho) Z^{s-\rho}L(s,\chi)$, where
$\widetilde V(v)=\int_0^\infty V(t)t^v\dd t/t$ initially for
$\re v>0$. Its pole at $s=\rho$ cancels. Move to $\re s=-2$,
apply $L(s,\chi)=\mathcal R_\chi(s)L(1-s,\bar\chi)$ and expand.
For a dyadic block $b\asymp D_0$ the kernel of the dual sum is
\[
 \frac1{2\pi\ii}\int
    \widetilde V(s-\rho) Z^{s-\rho}
          \mathcal R_\chi(s)b^{s-1}\dd s .
\]
For each finite block move to $s=1/2+\ii\gamma+\ii t$.
The gamma quotient has no poles in the crossed region and has
modulus one on this line. The kernel becomes
$Z^{1/2-\beta}D_0^{-1/2}b^{\ii\gamma}$ times a smooth function
of $b/D_0$ with uniformly bounded derivatives, by rapid decay
of $\widetilde V$ and $\beta-1/2\ge1/6$. For $D_0>C^{1/2+\lambda}$
use instead $\re s=-A$, where Stirling gives the extra bound
$\ll_A(C/(ZD_0))^{A+1/2}$ relative to the displayed scale.
Summing trivially there saves any prescribed power by choosing $A$.
For short blocks the total is $\ll Z^{1/2-\beta}C^{\lambda/2}$.
Conjugating each remaining sum and using the supposed bound costs
per block at most
\[
 Z^{1/2-\beta} D_0^{\sigma-1/2-\kappa}
     \le C^{-\kappa/2+\lambda/2}.
\]
Consequently $IS=o(1)$, a contradiction.

For the common lists put a fixed smooth cutoff around the dyadic
support and expand the smooth factor in $\log(a/D_0)$. Its
Fourier coefficients have uniformly bounded absolute sum with
any fixed polynomial weight. In the coupled blocks above the
two frequency shifts can be taken on the same fixed period.
Truncate the coupled and the individual expansions at
$C^\kappa$ each. The discarded tails are arbitrarily small powers
of $C$ even with trivial bounds on the sums. Thus it suffices
to test the fixed cutoff times the modes of index at most
$2C^\kappa$ and either coefficient sequence. If all these tests
failed with sufficiently small constant, the bounds used above
would hold by absolute summation. Including the logarithmically
many lengths proves the lemma.
\end{proof}

\subsection{Comparing two zeros}

\begin{proof}[Proof of Proposition~\ref{prop:density}]
For $f=0$ the finite-order theorem in \cite{ERH} excludes these
zeros. For each remaining character split its zeros into
$O(C^\kappa\log(2C))$ lists with ordinates at least $C^\kappa$
apart, by the unit interval bound and greedy coloring. Pool equal
list numbers across characters. Work within one list and one
common test of Lemma~\ref{lem:detect}. Split also by the exact
finite conductor $\fc\mid\m$ of the primitive character. The number
of choices is $O_{K,\eta}(Q^\eta)$ for each $\eta>0$ by the divisor
bound. Within a group, evaluate the detector and its powers on ideals
prime to $\fc$, using the primitive characters. This keeps the Euler
factors at primes dividing $\m$ but not $\fc$ in the detector.
On taking a quotient in the inner product, the omitted factors are
only those above $\fc$.

Raise each sum to the $k$th power and collect ideals of norm
$\asymp_k N=D_0^k$. The character remains $\chi$ because
$\chi(\fa_1)\cdots\chi(\fa_k)=\chi(\fa_1\cdots\fa_k)$. The common coefficients have squared norm
$O_{k,\eta}(N^{1+\eta})$ for any $\eta>0$, by the ideal divisor
bound. For a zero indexed by $j$ put
\[
 v_j(\fa)=\chi_j(\fa)(\N\fa)^{-\ii\gamma_j}\Omega(\N\fa/N)
\]
with a smooth real cutoff one on that support. Then
$\|v_j\|^2\ll_k N$. If within a group of $J$ indices each quotient
at the difference height has conductor at most $C_*$, then
\begin{equation}\label{eq:gram}
 J N^{2\sigma-2\kappa}
 \ll_{k,\eta,\kappa} N^{1+\eta}
       (N+J C^\eta C_*^{1/2}).
\end{equation}
Indeed Mellin inversion of $\Omega^2$ for an off-diagonal inner
product gives the quotient $L$-function. Shift to a line just
left of zero and use the functional equation. The deleted Euler
factors there cost at most $2^{\omega(\m)}Q^{a}$ on $\re s=-a$,
where $\omega$ counts prime ideal factors. This is $O_\eta(C^\eta)$
after reducing $a$ and the other small losses. The only possible
pole occurs for identical characters. The ordinates are then
separated by $C^\kappa$, so rapid decay makes its residue negligible
for bounded $k$. The largest absolute row sum of the Gram matrix
bounds its operator norm, proving \eqref{eq:gram}. This is the
Hal\'asz--Montgomery argument, followed below by subdivision as
in the large-value method of Huxley \cite{LV}.

The choice of power matters. Set
\[
 a_\sigma=\max\left(\frac13,\frac1{6\sigma-2}\right)
\]
and take the first $k$ with $N\ge C^{2a_\sigma}$. Then
\begin{equation}\label{eq:power}
 C^{2a_\sigma}\le N\le C^{3a_\sigma+2\lambda}.
\end{equation}
If $D_0\le C^{a_\sigma}$ use minimality. Otherwise $k=2$,
since $D_0<C^{2a_\sigma}$ and $D_0^2\ge C^{2a_\sigma}$.
In either case $k$ is bounded in terms of $\kappa$.

Choose $\nu>0$ small, $\kappa\ll\nu$ and then $\eta\ll\kappa$.
Set $C_*=N^{4\sigma-2}C^{-\nu}$. We need at most
\begin{equation}\label{eq:groups}
 O_K\big(P(1+C/C_*)\big)
\end{equation}
groups. To see this, the restriction of the finite part to
residue units gives a character modulo $\m$.
For $\m'\mid\m$ group these characters by cosets of the subgroup
inflated from $\m'$. There are at most $\phi(\m)/\phi(\m')$
cosets, and the finite conductor of any quotient within a coset
divides $\m'$. A possible ideal class character has conductor
one. Also subdivide $f/d$ and $\gamma$ into intervals of side
$R'$ between $1$ and $R$. The quotient conductor is at most
$c'_K \N\m'(R')^2$. If $C_*/c'_K\ge Q$, take $\m'=\m$ and
$R'=\min(R,\sqrt{C_*/(c'_K Q)})$. Otherwise take $R'=1$,
building $\m'$ from the unit ideal by adding prime ideal factors
of $\m$ until the next step would exceed $C_*/c'_K$. Its norm
is then greater than $C_*/(c'_K P)$. Bounded $C$ can be absorbed.
Since $\phi(\m)/\phi(\m')\le Q/\N\m'$, these choices give
\eqref{eq:groups}. No independence between the finite and real
parameters has been assumed.

The term containing $J$ on the right of \eqref{eq:gram} can now
be absorbed, thanks to $C^{-\nu/2}$. Summing the resulting bound
over groups, tests and lists costs at most
\[
 P C^{O(\nu)}
 \big(N^{2-2\sigma}+C N^{4-6\sigma}\big).
\]
By \eqref{eq:power} the two exponents of $C$, apart from small
losses, are at most $3a_\sigma(2-2\sigma)$ and
$1+2a_\sigma(4-6\sigma)$. They coincide for
$2/3\le\sigma\le5/6$, and above $5/6$ the first is larger.
Their maximum is $r(\sigma)$. Choosing $\nu$ sufficiently small
proves the proposition.
\end{proof}

\subsection{A bound using both widths and an arbitrary modulus}
\label{sec:area}
We now prove the estimate used for the area condition in
Theorem~\ref{thm:area}. The key is to count nearby pairs after imposing
the residue condition. A difference of two generators then lies in the
modulus ideal, so the number of possible differences decreases with
its norm, even for a prime modulus.

For a modulus $\fc$ use all the characters of Section~\ref{sec:char},
including both choices of sign conditions when needed. We may use the
narrow group throughout, restricting back to any subfamily at the end.
Write $d_\fc$ for its unit period, $Q_\fc=\N\fc$ and
$\lambda_{f,\psi}=\chi_f\psi$ for its characters. For the unit ideal
use the same definition with the totally positive units.
Here $d_\fc$ times the narrow ray class number is $\ll_K Q_\fc$.

\begin{lemma}\label{lem:pairmean}
Let $U,T,Z\ge1$. For each character with $|f|\le d_\fc U$ take
any set of ordinates $|t|\le T$ separated by at least one.
For coefficients supported on $\N\fa\asymp Z$, with
$|a_\fa|\ll_\eps Z^\eps$ for every $\eps>0$, we have
\[
 \sum_{f,\psi,t}
 \left|\sum_{(\fa,\fc)=1}a_\fa\lambda_{f,\psi}(\fa)
              (\N\fa)^{-\ii t}\right|^2
 \ll_\eps (Z Q_\fc UT)^\eps Z\,(Q_\fc UT+Z).
\]
\end{lemma}
\begin{proof}
First integrate in $t$ with a smooth majorant of $[-T-1,T+1]$
at scale $T$. The passage back to separated ordinates uses the
one-dimensional Sobolev inequality on intervals of radius $1/2$.
After removing $Z^{-\ii t}$ the derivative just inserts the
bounded weight $-\ii\log(\N\fa/Z)$.

Split the ideals by ordinary ideal class. For one class choose a
fixed integral ideal $\fb$ such that $\fa\fb=(\alpha)$, and choose
one generator with both absolute coordinates comparable to $\sqrt Z$
by reduction by units. We need no coprimality condition on $\fb$.
Split by signs and into intervals for $x(\alpha)$ of length at most
$1/4$. Only boundedly many pieces are needed. Use Cauchy--Schwarz
over the pieces.

For a pair $\alpha,\beta$ in one piece, summation over the ray
characters requires a totally positive generator of their ratio
congruent to one. If one exists it is
$\epsilon_0^j\alpha/\beta$ up to sign, for a unique $j\bmod d_\fc$.
The remaining phase is
$e(f(x(\alpha)-x(\beta)+j)/d_\fc)$.
Majorize the sum over $f$ by a nonnegative Schwartz function
of $f/(d_\fc U)$ whose Fourier transform is supported in $(-1/2,1/2)$.
To construct it, choose a nonnegative smooth bump of integral one
supported sufficiently near zero. Its inverse Fourier transform is
then close to one on $[-1,1]$. Take the absolute square and scale up.

By Poisson summation the only possible terms have
$U|x(\alpha)-x(\beta)+n|<1/2$ with $n\equiv j\bmod d_\fc$.
Since the two angles differ by at most $1/4$, only $n=0$ is
possible. Hence $\alpha/\beta$ itself is congruent to one, as
the two generators have matching signs. In particular
$\alpha-\beta\in\fc\fb$, since $\beta$ locally generates $\fb$
at the primes dividing $\fc$. Including the smooth integral in
$t$, the absolute weight per pair apart from the coefficients is
\[
  \ll_A Q_\fc UT
   (1+U|x(\alpha)-x(\beta)|+T|\log|\N_{K/\Q}(\alpha/\beta)||)^{-A}.
\]

Set $R=\max(U,T)$, $S=\min(U,T)$.
For $D\ge1$ count the pairs for which the
two distances are at most $D/U,D/T$. Each difference
$h=\alpha-\beta$ has size $\ll D\sqrt Z/S$ in an integral basis,
since the two log coordinates determine the two absolute embeddings.
There are $O(Z)$ pairs on the diagonal. For $h\ne0$ write $h=g h_0$
in that basis with $g$ a positive integer and $h_0$ primitive.
If $U\ge T$, the ratio condition gives
$|\det(\alpha,h)|\ll DZ/U$ by taking the area in the two embeddings.
If $T>U$, the signed norm difference has absolute value $\ll DZ/T$,
and equals $\operatorname{Tr}_{K/\Q}(\alpha\bar h)-\N_{K/\Q}h$.
In either case the coefficient vector of the integral linear form
in $\alpha$ is a fixed nonsingular integral matrix times $h$.
Its content is comparable to $g$ by the adjugate identity.
Counting the possible levels and then the lattice points along
each level gives at most
\[
        \ll (1+DZ/(Rg))(1+\sqrt Z/|h_0|)
\]
choices of $\alpha$. Here $|\cdot|$ denotes the coordinate supremum
norm.

Write $Y=C_K D\sqrt Z/S$. In the terms from the first $1$ in
the first parenthesis, drop the congruence. Summing over $g\le Y$
and $0<|h_0|\le Y/g$ costs
$O(Y^2+\sqrt Z\,Y\log(2+Y))$.
In the other terms retain $h\in\fc$. Nonzero elements of $\fc$
have length $\gg_K\sqrt{Q_\fc}$ by their norms, as do differences
of distinct elements. Thus there are $O(Y^2/Q_\fc)$ nonzero choices
and the sum of $1/|h|$ is $O(Y/Q_\fc)$ by dyadic subdivision.
Since $g|h_0|=|h|$, these terms cost
\[
   \ll \frac{DZ}{R}\left(\frac{Y^2}{Q_\fc}
                       +\frac{\sqrt Z\,Y}{Q_\fc}\right).
\]
Indeed the first sum uses $\sum_{g\le Y}(Y/g)^2\ll Y^2$
and $\sum_{g\le Y}Y/g\ll Y\log(2+Y)$. Since $S\ge1$ and $RS=UT$,
the displayed bound is $\ll_K (D^3+D^2)Z^2/(Q_\fc UT)$.
Using $\log(2+Y)\ll_K D\log(2Z)$ in the first sum gives in total
$\ll D^4\log(2Z)(Z+Z^2/(Q_\fc UT))$.

Summing the preceding pair count over doubling ranges with $A>6$
proves the lemma.
\end{proof}

\begin{proposition}\label{prop:joint}
For $2/3\le\sigma\le B$ put
$\rho(\sigma)=4(1-\sigma)/(3-2\sigma)$. The number of zeros
in Proposition~\ref{prop:density} is also
\[
                       \ll_\eps (QUT)^{\rho(\sigma)+\eps}.
\]
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:detect} and the list separation from
Proposition~\ref{prop:density}. Group by exact primitive finite
conductor $\fc\mid\m$, at divisor cost. Each primitive character
occurs at most once in the original family, since restriction to
ideals prime to $\m$ recovers the original character, and the
archimedean parameter determines $f$. Its frequency $f/d$ is
an integral multiple of $1/d_\fc$ by triviality on the totally
positive units congruent to one modulo $\fc$. Thus this group is
contained in the narrow family of Lemma~\ref{lem:pairmean}.
The zero-free finite-order input treats frequency zero as before.

Put $G=QUT$ and $Y=G^{1/(3-2\sigma)}$. Raise the detector to the
first positive integral power with length $Z\ge Y$. Then $Z\le Y^2$
for large $G$, since $C^{1/2+\lambda}\ll G^{1+2\lambda}$ and
$2/(3-2\sigma)\ge6/5$. The power is bounded for fixed detector
loss since $G\ll C$. Collect the ideals as in
Proposition~\ref{prop:density}. Lemma~\ref{lem:pairmean} bounds
the count in one group, up to arbitrarily small powers of $G$, by
\[
      (G+Z) Z^{1-2\sigma}
         \le GY^{1-2\sigma}+Y^{4-4\sigma}
         =2G^{\rho(\sigma)}.
\]
Here $Z^{1-2\sigma}$ decreases, so use $Z\ge Y$ in the term
with $G$. The other term $Z^{2-2\sigma}$ increases, so use
$Z\le Y^2$. These endpoints give equal costs.
Choose the detector loss first sufficiently small in terms of
$\eps$, then the divisor and mean value losses. This absorbs
the lists and the choice of common coefficients.
\end{proof}

\section{Returning to the two intervals}\label{sec:cut}

To count right up to each endpoint, we bound the indicator of
each interval from above and below by smooth functions. The
difference between the two counts is small if the smoothing strips
are narrow. Making them too narrow, however, forces us to count
zeros to greater heights. We keep track of both costs.

\begin{proof}[Proof of Theorem~\ref{thm:prime}]
Put $\delta_0=\frac1{20}\sqrt{A/X^{1/3}}$.
Bracket the two interval indicators by smooth nonnegative
functions $F(\N\fa/X)$ and $V(x(\alpha))$ on each side.
For $F$ enlarge or shrink the interval at each end by
$2\delta_0\Delta$ and convolve with a smooth probability kernel
supported in $[-\delta_0\Delta,\delta_0\Delta]$. Use
$\delta_0\ell$ for $V$. This treats either convention at a boundary.
The integrals are respectively $\Delta(1+O(\delta_0))$ and
$\ell(1+O(\delta_0))$. In bounded vertical strips, for every fixed $J$,
\begin{align}
 |\widetilde F(s)|&\ll_J
 \min(\Delta,(1+|\im s|)^{-1})
 (1+\delta_0\Delta|\im s|)^{-J},\label{eq:F}\\
 |\widehat V(y)|&\ll_J
 \min(\ell,(1+|y|)^{-1})(1+\delta_0\ell|y|)^{-J}.
 \label{eq:V}
\end{align}
For the first estimate use integration by parts in the log variable.
Derivatives of positive order $j$ have $L^1$ norm
$O_j((\delta_0\Delta)^{1-j})$ there. For the second, translation
changes only a complex phase.

Initially sum over powers of prime ideals with the ideal von
Mangoldt weight $\Lambda_K(\p^k)=\log\N\p$, using \eqref{eq:expansion}.
The extra powers cost $O_K(\sqrt X\log^2(2X))$, since each ideal
has at most two contributing generators in the enlarged interval.
This is permissible even after dividing by the main term, since
$E\le A\le X^{1/3}$ and $E X^{-1/2}\le\sqrt{A/X^{1/3}}$.

\paragraph{Explicit formula.}
For $\chi=\chi_f\psi$ write $\chi^*$ for its primitive character.
For the smooth norm weight just described,
\begin{align}
 \sum_{(\fa,\m)=1}\Lambda_K(\fa)\chi(\fa) F(\N\fa/X)
 &=\one_{\chi=1}X\widetilde F(1)
   -\sum_\rho X^\rho\widetilde F(\rho)
   +O_K(\log^2(2XQ(2+|f|/d))).\label{eq:explicit}
\end{align}
The sum uses nontrivial zeros of $L(s,\chi^*)$. For completeness,
restore the primes dividing $\m$ at cost $O(\log(2Q)\log(2X))$.
Integrate the primitive negative logarithmic derivative against
$X^s\widetilde F(s)$ from $\re s=2$ to $-1/2$. The only pole of
an $L$-function occurs for the trivial character. The gamma factors
give at most two trivial zeros on $\re s=0$, counted with their
orders. On the new line the functional equation and absolute
convergence at $3/2$ bound the logarithmic derivative by
$O_K(\log(2Q(2+|f|/d+|\im s|)))$. Integration using \eqref{eq:F}
gives the stated error since $(\delta_0\Delta)^{-1}$ is polynomial
in $X$. The horizontal integrals vanish along heights avoiding
zero ordinates by a small constant times the reciprocal of the
local logarithmic conductor. Such heights exist in each unit
interval by the local zero count. The usual partial fraction
formula there gives a logarithmic derivative of order at most
the squared logarithm \cite[Chapter 5]{IK}. This proves
\eqref{eq:explicit}.

The principal term of \eqref{eq:expansion} gives the desired
main term within relative error $O(\delta_0)$. In the ordinary
error terms summing over $\psi$ cancels $|H|$ in the denominator,
and $d^{-1}\sum_f|\widehat V(f/d)|\ll\log(2X)$.
This estimate still costs only powers of logarithms with fixed
logarithmic weights. These errors are smaller than the allowance
for prime powers.

\paragraph{Where to switch estimates.}
A direct count uses both widths, while the estimate for zeros
farther to the right pays mainly for the narrower one. To balance
the two, set
\[
 \sigma_0=\frac23+\frac{\log(D/E)}{2\log X},
 \qquad z=\frac{A}{X^{1/3}} .
\]
Since $E\le D\le E^2$ and $DE\le X^{2/3}$, we have
$1\le D/E\le (DE)^{1/3}\le X^{2/9}$, hence $2/3\le\sigma_0\le7/9$.
Two identities explain this choice,
\begin{equation}\label{eq:switch}
 E X^{\sigma_0-1}=z,\qquad
 X^{\sigma_0-1}D^{r_0}=z^{r_0},\qquad
 r_0=r(\sigma_0)=\frac{1-\sigma_0}{\sigma_0-1/3}.
\end{equation}
For the second, use $D/z=X^{\sigma_0-1/3}$.

Group $1+|f|/d$ and $1+|\gamma|$ into dyadic blocks of sizes
$U,T$ starting at one. By \eqref{eq:F}--\eqref{eq:V}, taking
$J$ large allows truncation at $X^{10}$ with an arbitrarily
small error in negative powers of $X$. For $\beta\le\sigma_0$
use the elementary bound $O(T\log(2QUT))$ for the number of
zeros per character in the block. Since $U|\widehat V|\ll1$
and $T|\widetilde F|\ll1$, this costs $O_\eps(X^{\sigma_0+\eps})$
in absolute terms. The relative cost is $O_\eps(X^\eps z)$
by \eqref{eq:switch}. This step keeps the full area $\Delta\ell$.

\paragraph{Zeros farther right.}
Partition $[2/3,B]$ by a fixed mesh of spacing less than $\eps$.
The interval containing $\sigma_0$ is covered by the elementary
bound up to its right endpoint, at the cost of another $X^\eps$.
This lets us use Proposition~\ref{prop:density} only at fixed
values of $\sigma$. For each remaining left endpoint $\sigma$ put
$r=r(\sigma)$ and $R=\max(U,T)$. By that proposition the relative
contribution is
\begin{equation}\label{eq:block}
 \ll P X^{\sigma-1+O(\eps)} Q^r R^{2r}
 \frac{(1+\delta_0 w R)^{-3}}
 {\max(1,\ell U)\max(1,\Delta T)} .
\end{equation}
The denominator is at least $\max(1,wR)$. For a fixed block the
logarithm of the $\sigma$-dependent bound is convex since $QR^2\ge1$.
It suffices to bound the expression at $\sigma_0$ and $B$.
At $\sigma_0$ we have $1/2\le r_0\le1$, so the bound apart from
$P X^{O(\eps)}$ is at most a constant times
\[
 X^{\sigma_0-1}D^{r_0}\delta_0^{1-2r_0}
 \ll z^{r_0}(\sqrt z)^{1-2r_0}=\sqrt z .
\]
At $B$ we have $2r(B)<1$. The corresponding bound is
$X^{B-1}D^{r(B)}=(D^2/X)^{1-B}$. The smoothing error is
$O(\sqrt z)$. Sum the logarithmically many blocks and take all
initial losses small compared with the prescribed $\eps$.
This proves \eqref{eq:main}.
\end{proof}

For $A\le X^{1/3-\delta}$ one can take any
\[
 0<c<\min\{\delta/2,(1-B)(1/9+8\delta/3)\}
\]
when $P$ is bounded or grows more slowly than every power of $X$.
This follows from $D\le A^{4/3}$.

\begin{proof}[Proof of Theorem~\ref{thm:area}]
Now take $\delta_0=(E/X^{\omega_*})^{r_*}/20$ in the same
two smooth brackets. Equations \eqref{eq:F}--\eqref{eq:explicit}
apply unchanged, since the inverse widths and the inverse smoothing
parameter are polynomially bounded. The relative cost of prime
powers and the ordinary errors is $O_\eps(X^\eps E X^{-1/2})$.
For $\beta\le2/3$ the unit-interval count costs
$O_\eps(X^\eps E X^{-1/3})$ in relative terms. Both bounds fit
because $E\le X^{\omega_*}$, $\omega_*<1/3$ and $0<r_*<1$.

Partition $[2/3,B]$ into intervals of length at most $\eps$.
For the left endpoint $\sigma$ of each interval use
Proposition~\ref{prop:joint} in the same dyadic blocks as before.
Writing $\rho=\rho(\sigma)$, the relative cost, up to
$X^{O(\eps)}$, is at most
\[
  X^{\sigma-1}\frac{(QUT)^\rho}
   {\max(1,\ell U)\max(1,\Delta T)}
   \le X^{\sigma-1} E^\rho
   \le (E/X^{\omega_*})^{r_*}.
\]
The first inequality uses $0<\rho\le1$. For the second use
$(1-\sigma)/\rho=(3-2\sigma)/4\ge\omega_*$ and $\rho\ge r_*$.
There are only logarithmically many dyads per variable after the
smooth truncations. Decrease the auxiliary losses and include the
smoothing errors to conclude.
\end{proof}

\section{Changing representatives over $\Q(\sqrt2)$}\label{sec:seven}

We now return to $K=\Q(\sqrt2)$, with $\epsilon_0=1+\sqrt2$.
The ring is norm Euclidean, as rounding the two coefficients of
a quotient gives a remainder ratio of absolute norm at most $1/2$.
Let $\mathfrak l=(7,\sqrt2-3)$, $M=7^j$, $j\ge1$, and take
$\m=\mathfrak l^j$ or $7^j\OO$. Write $b=1$ or $2$ respectively,
so $Q=M^b$. With $n=3\cdot7^{j-1}$ we have
\[
 \begin{array}{c|cc}
     &d&|H|\\ \hline
 b=1& n&1\\
 b=2& 2n&n
 \end{array}
\]
Indeed $\epsilon_0$ reduces to $4$ at $\mathfrak l$ and the
signed field norm of $\epsilon_0^3-1$ is $-14$. The valuation
at $\mathfrak l$ increases by one on each seventh powering
of a unit congruent to one, by the binomial theorem.
At the second prime the value is $-1/\epsilon_0$ under the
conjugate identification. At exponent $n$ the first component
is one and the second is minus one. Only a simultaneous sign
can be removed. This gives the asserted orders, and
\eqref{eq:mass} gives the group sizes.

Choose sections $s_0,s_1:H\to G$ of $G\to H$ and weights
$|a_i(c)|\le1$ before sampling any ideal. For $\fa=(\alpha)$
prime to $7$, denote its class by $h_\alpha$ and set
\begin{align}
 s_0(c)[\alpha]&=\epsilon_0^{k(c,\alpha)}s_1(ch_\alpha),&
 z(c,\fa)&=x(\alpha)-k(c,\alpha)\pmod d,\label{eq:z}\\
 \xi(\fa)&=e(x(\alpha)),&
 W_I(\fa)&=\av_{c\in H}\overline{a_0(c)}a_1(ch_\alpha)
                       \one_I(z(c,\fa)).\label{eq:W}
\end{align}
Here $I$ is an arc of length $l\le d$ on the circle of length $d$.
Changing the generator by a unit changes both terms in $z$ by
the same integer. The real values attainable for a generator
carrying the first representative to the second, up to sign,
are exactly $z+d\Z$. In particular the smallest logarithm of the
ratio of the larger to the smaller absolute embedding is
$2L\,\operatorname{dist}(z,d\Z)$.

\begin{corollary}[One starting class]\label{cor:one}
Take $b=2$ and $M\le X^{1/6}$. Fix any $c\in H$.
For each target $t\in H$ choose its own arc $I_t$ of length at
most one and coefficient $|b_t|\le1$. Write $t(\p)=ch_\alpha$
for $\p=(\alpha)$ and let $r=0,1$. Then
\begin{align}
 &\sum_{\substack{X<\N\p\le2X\\\p\nmid7}}
 (\log\N\p)\,\xi(\p)^r b_{t(\p)}
       \one_{I_{t(\p)}}(z(c,\p)) \notag\\
 &\quad=\frac{X}{d|H|}\sum_{t\in H} b_t\int_{I_t} e(ru)\dd u
   +O_\eps\left(X^\eps(X^{5/6}+X^B M^{-(4B-3)})\right).
 \label{eq:fixed}
\end{align}
For $X^{1/26}\le M\le X^{1/6}$ this error is
$O_\eps(X^{5/6+\eps})$. In particular the main term vanishes
for $r=1$ when all arcs have length one.
\end{corollary}
\begin{proof}
For target $t$, lift $s_1(t)/s_0(c)$ to a reduced residue modulo
$7^j\OO$, choosing one sign once and for all. The eligible prime
ideals correspond exactly to prime elements in that residue
with $x$ in a real lift of the target arc. Indeed the unit
adjustment in \eqref{eq:z} gives this generator, with sign
chosen to match the residue. Use half-open arcs. For length
$u\ge u_0=(M^2 X^{-1/3})^{2/3}$ Theorem~\ref{thm:prime} with $\Delta=1$
gives absolute error at most
\[
 \ll_\eps X^\eps
 (X^{5/6}u^{1/4}/M+X^B M^{2-4B}u^{4B-3})
\]
per target. Shorter subarcs are bounded by enlarging to $u_0$
and using positivity for $r=0$. The enlarged main term is
$O(Xu_0/M^2)=O(X^{5/6}u_0^{1/4}/M)$. Bounding both powers
of $u$ by one gives a common bound for every subarc, including an endpoint by
using a covering arc. Partial summation against $e(ru)$ on an
interval of length at most one costs a bounded factor, since
$e(z)=\xi(\p)$. Sum over $|H|\asymp M$ targets.
Finally $B-(4B-3)/26<5/6$.
\end{proof}

\paragraph{A different advantage of averaging.}
Keeping the same arc for all targets and averaging over starting
classes allows every polynomially bounded modulus in this family.
It also lowers the first exponent from $5/6$ to $7/9$.

\begin{theorem}\label{thm:moving}
For $r=0,1$, $M\le X^A$ and $X\le X_0<X_1\le 2X$, put
$\kappa_b=1-2b(1-B)$. Uniformly in all the sections, weights
and arcs above,
\begin{align}
 &\sum_{\substack{X_0<\N\fa\le X_1\\(\fa,7)=1}}
 \Lambda_K(\fa)\xi(\fa)^r W_I(\fa) \notag\\
 &\quad=\frac{X_1-X_0}{d}\,
 \overline{\av_H a_0}\,\av_H a_1\int_I e(rt)\dd t
 +O_{A,\eps}\left(X^\eps\min\left\{X^B,
 (1+l)(X^{7/9}+X^B M^{-\kappa_b})\right\}\right).
 \label{eq:moving}
\end{align}
The estimate holds also for degree-one primes alone.
\end{theorem}

\begin{proof}
Choose $\omega_f\in\widehat G$ with
$\omega_f(\epsilon_0)=e(-f/d)$, trivial for $d\mid f$.
Extend from the cyclic unit subgroup by taking roots.
For the mode $e(fz/d)$ the defining identity gives
\[
 e(fz/d)=e(fx(\alpha)/d)\omega_f([\alpha])
         \omega_f(s_0(c))\overline{\omega_f(s_1(ch_\alpha))}.
\]
Set $u_{i,f}=a_i\overline{\omega_f\circ s_i}$.
With Fourier coefficients normalized by the group order,
the average over $c$ yields weights
\[
 B_{f,\psi}=\overline{\widehat u_{0,f}(\psi)}
                    \widehat u_{1,f}(\psi),\qquad
 \sum_\psi |B_{f,\psi}|\le1
\]
by Parseval and Cauchy--Schwarz. The actual characters are
\begin{equation}\label{eq:actual}
 e((r+f/d)x(\alpha))\,\omega_f([\alpha])\,\psi(h_\alpha).
\end{equation}
They are the family of Section~\ref{sec:char} with index $f+rd$,
up to relabeling $\psi$. Only $f=-rd$, $\psi=1$ gives the pole.

For sharp endpoints we can smooth without changing the values
on the finite sample. Balance each generator by a unit to have
$|x|\le1/2$. For two such generators $u,v$ with norms $O(X)$
the circle distance between their $x$ values modulo one, if
nonzero, is $\gg X^{-1}$. Indeed adjust one by a bounded unit.
The difference of $|u\bar v|$ and $|\bar u v|$ in the first
embedding, if nonzero, has absolute value at least one, since
the sum or difference belongs to $\Z$ or $\sqrt2\Z$.
Both quantities are $O(X)$. Integer shifts in \eqref{eq:z}
preserve the lower bound for distinct positions modulo $d$.
Norm ordinates scaled by $X$ are separated by $1/X$.
Move each endpoint by $O(X^{-4})$ to leave a gap of at least
$X^{-4}$ from any sampled point and convolve at half that scale.
When the two endpoints are near the same point, include or
exclude that point as prescribed, using a small arc or its
complement if needed. Identical atoms always have the same
membership. Changes to the main term are $O(X^{-3})$.

The resulting angular coefficients in a block $1+|f|/d\asymp U$
are $\ll (1+l)/(dU)$. Their absolute sum is $O(1)$ per block
except in the first block, where summing $O(1/|f|)$ for $f\ne0$
costs $O(\log(2d))$.
The norm transform costs $O(1/T)$ for ordinates of size $T$.
Both tails beyond $X^{10}$ decay to arbitrary power accuracy.
Apply \eqref{eq:explicit} and restore the possible missing
prime over $7$ at logarithmic cost. The pole gives the displayed
main term. The local zero count together with the sum bound on
$B_{f,\psi}$ gives $O_{A,\eps}(X^{B+\eps})$, or
$O_{A,\eps}(X^{7/9+\eps})$ for zeros up to $7/9$.

For larger real parts use Proposition~\ref{prop:density}.
With the same subdivision as in \eqref{eq:block}, a block costs
\[
 \ll (1+l) X^{\sigma+O_A(\eps)}
 M^{b r(\sigma)-1}\frac{\max(U,T)^{2r(\sigma)}}{UT}.
\]
Here $P=7$ and $d\asymp M$. Since $2r(\sigma)\le1$, the last
factor is at most one. Convexity gives the endpoints $7/9$
and $B$, and $b/2-1\le0$. Absorbing all small losses gives
\eqref{eq:moving}. Prime powers with exponent at least two and
inert primes cost $O(\sqrt X\log^2(2X))$.
\end{proof}

\paragraph{Consequences and limit of the estimate.}
If $l$ is bounded by a fixed power of $\log X$, the error is
$O_\eps(X^{5/6+\eps})$ for $M\ge X^{1/48}$ when $b=1$ and
$M\ge X^{1/26}$ when $b=2$. For $r=1$ each interval of integral
length has zero main term. Partial summation also permits any
fixed compactly supported weight of bounded variation in
$\log(\N\fa/X)$, after splitting its support into finitely many
dyadic intervals. For example the weight
$g_h(u)=\int_0^h e^y\one_{(0,h)}(u+y)\dd y$
replaces $X_1-X_0$ by $Xh(e^h-1)$, by integration in $u$.

With both weights one, $r=0$ and the prime powers sampled in
$(X,2X]$ with probability proportional to $\Lambda_K$, also
sampling $c$ uniformly, the probability of
$\operatorname{dist}(z,d\Z)\le dt$ is
$2t+O_\eps(X^{B-1+\eps})$ for $0\le t\le1/2$.
This follows by dividing the arc estimate by the full-circle
estimate. Tail integration gives mean minimum logarithmic
distortion $Ld/2+O_\eps(dX^{B-1+\eps})$. For $r=1$ adding all
the arcs recovers the original frequency $\xi$. The gain on
short arcs gives no improved zero-free half-plane for $\xi$.

\section{Signed pairs of ideals}\label{sec:signed}

This section is independent of the sharp cutoff argument.
It shows why it helps to keep the two real coordinates separate.
Continue with $K=\Q(\sqrt2)$. Write $a=\N\fa$ and similarly for
other lowercase Gothic letters, and let $\mu=\mu_K$. Define
\[
 P_0(v)=\sum_{\fa}a\,\xi(\fa)e^{-a/v},\qquad
 z_i((\alpha))=\log|\sigma_i\alpha|/L\bmod1.
\]
The angular character $\xi$ uses the full log ratio before
reduction modulo one. Its value cannot in general be reconstructed
by subtracting representatives of $z_1,z_2$ and multiplying by $\pi$.

For squarefree ideals $\fd,\fe$ use
\[
 \fg=(\fd,\fe),\qquad
 \fh=(\fd/\fg,\overline{\fe/\fg}),\qquad
 \fd=\fg\fh\fm,\quad \fe=\fg\bar\fh\fnn ,
\]
where parentheses denote the ideal gcd and conjugation on ideals
is the field automorphism. For $1\le X\le Y$ and any
$|\lambda(\fg,\fh)|\le1$ put
\begin{equation}\label{eq:J}
 \J_X(W)=\sum_{\fd,\fe}
 \mu(\fd)\mu(\fe)\xi(\fd/\fe)
 P_0(X/\N\fd)\overline{P_0(X/\N\fe)}
 \lambda(\fg,\fh)W(\fd/\fe).
\end{equation}
For $W=\lambda=1$ this equals the squared modulus of
$\sum_\fa\phi(\fa)\xi(\fa)e^{-a/X}$, by $\phi=\mu*\N$.
The two M\"obius signs and the functions $P_0$ are kept fixed
when a window is expanded.

\begin{theorem}\label{thm:signed}
Fix $A>0$ and $\eps>0$.
\begin{enumerate}
\item For $M\le Y^A$ and the weight \eqref{eq:W}, evaluated
after deleting factors above $7$ from its argument only,
\[
 |\J_X(W_I)|\ll_{A,\eps}(1+l)Y^\eps
       (Y^{14/9}+Y^{2B}M^{-\kappa_b}).
\]
\item Let $q=1$ or $\epsilon_0^j=A_j+q\sqrt2$ with $j\ge1$.
Write $H_q$ for the ordinary ray group modulo $q\OO$ and
$c_q$ for the class after deleting factors over $q$.
For $c\in H_q$, arcs $I_i$ of lengths at most
$0<\Delta_i\le1$ and $S=q^2/(\Delta_1\Delta_2)\le Y^A$, put
\[
 W(\fa)=\one_{c_q(\fa)=c}
             \one_{I_1}(z_1(\fa))\one_{I_2}(z_2(\fa)).
\]
Then
\begin{equation}\label{eq:signed}
 |\J_X(W)|\ll_{A,\eps}
 Y^\eps\big(Y^{14/9}+Y^{2B} S^{-(2B-1)}\big).
\end{equation}
The three windows may be translated separately for each
$\fg,\fh$. One can also use $\fm/\fnn$ in the weight.
\end{enumerate}
Either bound holds with the diagonal removed and after integration
against $\dd X/X$ from $1$ to $Y$.
\end{theorem}

\subsection{An estimate for two real frequencies}

Set $\tau=\pi/L$. On ideals prime to $q$ the characters in part 2 are
\[
 \chi_{m,n,\psi}=\xi\, e(mz_1+nz_2)\psi
 =\xi^{1+m-n}\N^{\ii\tau(m+n)}\psi,\qquad \psi\in\widehat H_q.
\]
The real parameters are $\tau(1+2m),\tau(2n-1)$.
For $q=1$ take $H_q$ trivial. Otherwise
$|H_q|=q^{2+o(1)}$ as $q$ grows in the stated sequence. Indeed
$\epsilon_0^{2j}\equiv(-1)^j\bmod q\OO$ by taking norms,
$j\ll\log(2q)$ and $\phi(q\OO)=q^{2+o(1)}$.

\begin{lemma}\label{lem:two}
Let $U,V\ge1$, $q^2UV\le Y^{A'}$. Given $\eps>0$ one can take
$\delta>0$ arbitrarily small so that for $7/9\le\sigma\le B$
the number of triples $|m|\le U, |n|\le V,\psi\in\widehat H_q$
whose primitive $L$-function has a zero with $\beta\ge\sigma$
and $|\gamma|\le Y^\delta$ is
\[
 \ll_{\eps,\sigma,A'} (q^2UV)^{r(\sigma)} Y^\eps.
\]
\end{lemma}
\begin{proof}
The row $1+m-n=0$ has only norm shifts of finite-order characters
and contributes no such zeros by \cite{ERH}. Pick one zero for
each remaining triple and use Lemma~\ref{lem:detect} with
$C=c_K q^2 UVY^{4\delta}$. As in Proposition~\ref{prop:density},
group by exact finite conductor before forming inner products, at
a cost $Y^{o(1)}$. Split $m$ into residue classes modulo
$\lceil Y^{2\delta}\rceil$. If a quotient is a norm power,
then the two finite characters coincide and the differences
$m-n$ agree. For distinct triples its pole is displaced by at
least a constant times $Y^{2\delta}$ from the difference height.
This costs a negligible residue by rapid decay, as $C$ is
polynomial in $Y$.

Fix small $\nu$, then $\kappa\ll\nu$, then $\delta\ll\kappa$.
If $q^2\le C^{\sigma-2\nu}$ choose $N$ and $C_*$ as in
\eqref{eq:power} and its proof.
Since $2a_\sigma(4\sigma-2)\ge\sigma$ on this range,
$C_*\ge q^2 C^\nu$. Cut the two coordinates into rectangles
of sides $1\le U'\le U$, $1\le V'\le V$ with product
\[
 \min\{UV,C_*/(c'_K q^2 Y^{2\delta})\}.
\]
Take the first side as large as possible and fill the second.
The quotient conductor at the difference height is
$\ll q^2(U'+Y^\delta)(V'+Y^\delta)\le C_*$
with a suitable constant in the choice of sides.
The number of rectangles is $O(1+C/C_*)$, so
\eqref{eq:gram} gives the claimed bound as before.

If $q^2>C^{\sigma-2\nu}$, fix $(m,n)$ first. Within this group
the quotients are nontrivial finite-order characters at the
difference heights. The off-diagonal entries in \eqref{eq:gram}
are now $O_\eta(C^\eta D_0^{1/2})$, with $k=1$. Indeed shift
the Mellin line to $1/2+\eta'$ and use the finite-order zero
theorem and the disk bound below, with $\eta'$ sufficiently
small. The deleted factors cost $C^{o(1)}$. Since
$2\sigma>3/2$ and $D_0\ge C^{\kappa/100}$, take $\eta$ small
enough to absorb the term containing $J$. Each group costs
$C^{1-\sigma+O(\kappa)}$ and there are
$O(UV)\ll C^{1-\sigma+2\nu}$ frequency pairs.
Finally take $\nu$ small in terms of $A',\eps$, absorbing
the residue classes and the powers of $Y^\delta$.
\end{proof}

\paragraph{Disk bound used here and below.}
If the primitive function has no zeros to the right of $\beta_0$
up to height $Y^\delta$, then on $\re s\ge\beta_0+\eta$ up
to half that height its reciprocal is $O_\eta(Y^{o(1)})$
for conductors and parameters bounded by a fixed power of $Y$.
The same bound holds for the function with any pole removed.
For a norm shift with pole $1+\ii u$, first multiply by
$(s-1-\ii u)/(s+1-\ii u)$. Center disks at $2+\ii t$.
On the outer disk of radius $2-\beta_0-\eta/4$ the real part
of the Euler branch of the logarithm is $O(\log(2Y))$ by
polynomial growth, and the center value is bounded. The
Borel--Carath\'eodory inequality gives this bound for its
modulus on radius $2-\beta_0-\eta/2$. On radius $1/2$ the
logarithm is bounded by absolute convergence. Three circles
therefore gives $O_\eta((\log(2Y))^{1-c_\eta})$ on radius
$2-\beta_0-\eta$, for some $c_\eta>0$ and small $\eta$.
Exponentiate and restore the bounded factor for the reciprocal.
Bounded $Y$ can be handled by enlarging the constant.
With all heights available the same proof applies with $Y$
replaced by any polynomial bound for the conductor and height,
as used for the finite-order quotients. Compare
\cite[Lemma 4.2]{Liu}.

\subsection{Restoring the two signs}

\begin{proof}[Proof of Theorem~\ref{thm:signed}]
For a single Fourier mode let $\chi$ include $\xi$ as in
\eqref{eq:actual} with $r=1$, or as in Lemma~\ref{lem:two}.
At the deleted primes assign the values of the original mode,
which have modulus one. If the primitive function has no zero
with $\beta>\beta_0$ up to height $Y^\delta$, where
$7/9\le\beta_0\le B$, then the single mode in \eqref{eq:J}
is $O_\eta(Y^{2\beta_0+\eta})$, uniformly in $\lambda$.
Here $\delta$ is any fixed sufficiently small positive number,
and all parameters have polynomial size.

To prove this, fix $\fg,\fh$. At each rational prime, removing
the common ideal factors first and the opposite factors next
shows that $\fh$ contains at most one prime above each split
prime and no others. Its norm is coprime to $g$. The remaining
$\fm,\fnn$ are squarefree, with coprime norms, their norms
are prime to $h$, and $(\fm\fnn,\fg)=1$ as ideals.
Conversely those conditions give exactly the prescribed overlaps.
For instance a prime conjugate to one in $\fg$ is allowed in
$\fm$ if that conjugate is absent from $\fg$.
The overlap has phase $\chi(\fh/\bar\fh)$ and both signs
there cancel. The remaining signs are $\mu(\fm)\mu(\fnn)$.

Use Mellin variables $s,t$ for the two copies of $P_0$.
Outside primes dividing $gh$ or the deleted modulus the exact
factor from the remaining ideals is
\[
 A_p(s)+B_p(t)-1,\qquad
 A_p(s)=\prod_{\p\mid p}(1-\chi(\p)(\N\p)^{-s}),\quad
 B_p(t)=\prod_{\p\mid p}(1-\bar\chi(\p)(\N\p)^{-t}).
\]
Dividing by $A_p(s)B_p(t)$ leaves $1+O(p^{-\re(s+t)})$.
At exceptional primes use the actual restrictions above, dividing
by the corresponding primitive factors. The ratios are
$1+O(p^{-\min(\re s,\re t)})$ for real parts at least $7/9$,
since each local denominator is bounded away from zero.
The total remaining product is therefore
$O_\eta((ghQ')^\eta)$ for every $\eta>0$, where $Q'=7q$
with $q=1$ in part 1. The integrand, apart from this factor
and a bounded weight, is
\[
 \left(\frac X{gh}\right)^{s+t}
 \frac{\Gamma(s)L(s-1,\xi)\Gamma(t)L(t-1,\bar\xi)}
 {L(s,\chi^*) L(t,\bar\chi^*)}.
\]
In particular the two numerators have fixed parameters.
Start on real parts 3 and truncate at $Y^\delta/2$ with
arbitrarily small power error by gamma decay. Move both lines
to $\beta_0+\eta'$ using the disk bound, with $\eta'$ small.
The conjugate zeros are reflected in height, and a pole in
the denominator gives a zero of the integrand. The horizontal
sides are negligible. The series over $\fg,\fh$ converges
absolutely with weight $(gh)^{-2\beta_0+o(1)}$.
This proves the single-mode estimate after reducing small losses.

For the cuts truncate to $\N\fd,\N\fe\le Y^2$ with exponentially
small error. Indeed $P_0(v)$ decays exponentially for $v\le1$
and is bounded for $v\ge1$ by moving its Mellin line to $-1/2$,
crossing just the gamma pole at zero. The same bounds show
that the diagonal costs $O(Y)$. In part 1, after removing the
primes over $7$, the separation argument for \eqref{eq:z}
applies to ratios by clearing the denominators. The two
cross products have embeddings $O(Y^2)$ for balanced generators,
so distinct positions have gap $\gg Y^{-4}$.
In part 2 let $u,v$ be the analogous cross products. Their
absolute embeddings lie between a fixed positive constant and
$O(Y^2)$. To compare one log coordinate modulo one, adjust $v$
by a signed unit making that embedding close to the corresponding
one of $u$. The exponent has absolute value at most
$2\log Y/L+O(1)$, so the other embedding is $O(Y^4)$.
Unless the two elements now agree, the absolute norm of the
difference is at least one. Thus the log distance is
$\gg Y^{-6}$. The proof also applies to the residual ratios.

As in Section~\ref{sec:seven}, move the endpoints and smooth
at scale $Y^{-A-10}$ without changing any sampled value.
The resulting Fourier tails beyond $Y^{2A+15}$ are arbitrarily
small powers by repeated integration by parts. Extend each mode
back to the untruncated sum using the exponential tail.
In part 1, the character weights are those in \eqref{eq:actual}
and the angular coefficients are $\ll(1+l)/(dU)$ on each block.
The nonexceptional modes cost $Y^{14/9+\eps}$ by the absolute
coefficient sum. For the rest repeat the density calculation in
\eqref{eq:moving} with $T=Y^\delta$, counting a character once
by its rightmost zero and replacing $X^\sigma$ by $Y^{2\sigma}$.
The extra $Y^{O(\delta)}$ is harmless. This gives part 1.

In part 2 the ray coefficients have modulus $1/|H_q|$.
On a block $1+|m|\asymp U,\ 1+|n|\asymp V$, the two angular
coefficients have product at most a constant times
$\min(\Delta_1,U^{-1})\min(\Delta_2,V^{-1})$.
If the endpoints depend on $\fg,\fh$, divide by these common
bounds and absorb the remaining coefficients into $\lambda$.
Replacing the ratio by $\fm/\fnn$ is just such a translation.
Using Lemma~\ref{lem:two} and the single-mode estimate gives
a block bound
\[
 \ll Y^\eps \min(1,U\Delta_1)\min(1,V\Delta_2)
 \left(Y^{14/9}+Y^{2B}(q^2UV)^{-(2B-1)}\right).
\]
Indeed the exceptional layers before taking endpoints contribute
$Y^{2\sigma}(q^2UV)^{r(\sigma)-1}$ inside the parentheses,
and convexity applies again. For $0<c<1$,
$\min(1,U\Delta)U^{-c}\le\Delta^c$. Summing the logarithmically
many blocks with smaller initial losses gives \eqref{eq:signed}.
Integration costs at most a logarithm.
\end{proof}

For bounded $l$, part 1 gives $O_\eps(Y^{5/3+\eps})$
for $M\ge Y^{1/24}$ if $b=1$ or $M\ge Y^{1/13}$ if $b=2$.
In part 2, $S\ge Y^{1/24}$ suffices for the exponent $5/3$
in \eqref{eq:signed}. This includes one narrow coordinate of
width $Y^{-1/24}$, or two widths $Y^{-1/48}$ with $q=1$.
The proof also bounds the sum of all Fourier
blocks with $q^2UV\ge Y^{1/24}$ by $O_\eps(Y^{5/3+\eps})$
for any fixed rectangle, by the block bound before inserting
the widths. On the row $m-n=-1$ the single-mode bound improves
to $O_\eps(Y^{1+\eps})$ by the finite-order theorem. Indeed one
may use real parts $1/2+\eta'$ in both variables, since the
sum of those real parts still exceeds one.

Adding the windows of a partition restores $m=n=0$ and the
trivial finite character. Its angular character is $\xi$,
whereas the finite-order row is $m-n=-1$. Thus the estimates
leave open the cancellation for the full signed sum.

\paragraph{Authorship and checks.}
Zhongpai Gao directed this project. OpenAI Codex developed arguments,
wrote and revised the text and ran finite checks. These computations
test the algebra and examples. They do not verify the analytic
estimates or the external inputs.

\end{document}